\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{adjustbox}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{longtable,booktabs,array}
\usepackage{fancyhdr}
\allowdisplaybreaks

\makeatletter
\newcommand{\srcfnmark}[1]{\textsuperscript{(#1)}}
\newcommand{\srcfntext}[2]{%
  \begingroup
  \def\@thefnmark{(#1)}%
  \@footnotetext{#2}%
  \endgroup
}
\newcommand{\srcfn}[2]{%
  \begingroup
  \def\@thefnmark{(#1)}%
  \@footnotemark
  \@footnotetext{#2}%
  \endgroup
}
\makeatother

\renewcommand{\srcfnmark}[1]{\ifmmode{}^{(#1)}\else\textsuperscript{(#1)}\fi}

\usepackage[colorlinks=true,urlcolor=black,linkcolor=black,hyperfootnotes=false]{hyperref}   
\usepackage{pdfpages}
\usepackage[user,abspage]{zref}
\makeatletter\@ifpackageloaded{xcolor}{}{\usepackage{xcolor}}\makeatother
\hypersetup{hypertexnames=false,unicode=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,pdftitle={Luigi Bianchi, Lezioni di geometria differenziale, Volume I (1902): Italian text with English and Chinese AI translations},pdfauthor={Luigi Bianchi}}
\makeatletter
\newcommand{\DepositEntry}[3]{\par\begingroup\parindent=0pt\rightskip=2.6em plus 1fil\parfillskip=-\rightskip\hangindent=1.6em\hangafter=1\ifnum#1<0 \medskip\leftskip=0pt\textbf{\hyperlink{#3}{#2}}\else\leftskip=1.6em\hyperlink{#3}{#2}\fi\nobreak\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill\nobreak\hb@xt@2.6em{\hss\zref[abspage]{#3}}\par\endgroup}
\let\Deposit@maketitle\maketitle\let\Deposit@thanks\thanks
\newcommand{\DepositPart}[3]{\clearpage\begingroup\pagenumbering{arabic}\pagestyle{plain}\markboth{}{}\setcounter{section}{0}\setcounter{footnote}{0}\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\@ifundefined{c@chapter}{}{\setcounter{chapter}{0}}\global\let\maketitle\Deposit@maketitle\pdfbookmark[0]{#1}{part-#2}\hypertarget{part-#2}{}\zlabel{part-#2}\input{#3}\clearpage\endgroup}
\newcounter{DepositFloat}
\AtBeginEnvironment{longtable}{\stepcounter{DepositFloat}}\AtBeginEnvironment{table}{\stepcounter{DepositFloat}}\AtBeginEnvironment{figure}{\stepcounter{DepositFloat}}
\makeatother
\begin{document}
\pagenumbering{roman}\thispagestyle{empty}\pdfbookmark[0]{Title page}{deposit-title}
\begin{center}
\vspace*{1.6cm}
{\Large Luigi Bianchi\par}
\vspace{1.3em}
{\huge Lezioni di geometria differenziale\par}
\vspace{0.9em}
{\large Second edition, revised and considerably enlarged\\[0.3em] Volume I\\[0.3em] Pisa, Enrico Spoerri, 1902\par}
\vspace{2.2em}
{\large \hyperlink{part-orig}{Part I. Original text (Italian)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-zh}{Part III. Simplified Chinese translation (compiled pages)}\par}
\vspace{1.2em}
{\small Part~III is included as compiled pages: we have not yet found a way to deposit non-Western scripts as LaTeX source on Hexagon. Its editable LaTeX source is on GitHub, at \url{https://github.com/KokunoYumeto/bianchi-lezioni} (folder \texttt{geometria-differenziale/tex/zh-hans}), and the pages will be replaced by the source as soon as Hexagon can compile it.\par}
\vfill
{\small \textbf{AI-transcribed Italian text; AI-translated English and Chinese, under the coordination of Floris Alderliefste.}\par\medskip
Transcription and translations: OpenAI GPT-5.6 Sol in Codex and OpenAI models in ChatGPT, reasoning effort ultra (July to October 2026). Comparison of \S\,112 with the scan in the three languages: Claude Opus~5.5 (Anthropic), effort max, 27~October 2026. This one-document form: Claude Fable~5.2 (Anthropic), effort max.\par\medskip
Bianchi's text is in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par\medskip
Hexagon deposit of 15 December 2026. Source files of the edition: \url{https://github.com/KokunoYumeto/bianchi-lezioni}\par}
\end{center}
\clearpage
\pdfbookmark[0]{Contents}{deposit-contents}
\section*{Contents}
\DepositEntry{-1}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text (Italian)}{part-orig}
\DepositEntry{0}{PREFAZIONE}{orig-entry-1}
\DepositEntry{0}{CAPITOLO I. Curve a doppia curvatura}{orig-entry-2}
\DepositEntry{0}{CAPITOLO II. Forme differenziali quadratiche}{orig-entry-3}
\DepositEntry{0}{CAPITOLO III. Coordinate curvilinee sulle superficie. Rappresentazione conforme}{orig-entry-4}
\DepositEntry{0}{CAPITOLO IV. Formole fondamentali della teoria delle superficie}{orig-entry-5}
\DepositEntry{0}{CAPITOLO V. Rappresentazione sferica di Gauss. Coordinate tangenziali}{orig-entry-6}
\DepositEntry{0}{CAPITOLO VI. Curvatura geodetica. Linee geodetiche}{orig-entry-7}
\DepositEntry{0}{CAPITOLO VII. Superficie applicabili}{orig-entry-8}
\DepositEntry{0}{CAPITOLO VIII. Deformazione delle superficie rigate}{orig-entry-9}
\DepositEntry{0}{CAPITOLO IX. Superficie evolute e teorema di Weingarten}{orig-entry-10}
\DepositEntry{0}{CAPITOLO X. Sistemi \(\infty^2\) di raggi o congruenze rettilinee}{orig-entry-11}
\DepositEntry{0}{CAPITOLO XI. Spazî a \(n\) dimensioni. Ipersuperficie e curve di questi spazî}{orig-entry-12}
\DepositEntry{0}{Capitolo XII. Geometria pseudosferica a due dimensioni}{orig-entry-13}
\DepositEntry{0}{CAPITOLO XIII. Geometria degli spazi a curvatura costante}{orig-entry-14}
\DepositEntry{0}{Capitolo XIV. Le ipersuperficie negli spazî di curvatura costante}{orig-entry-15}
\DepositEntry{0}{Indice delle materie del primo volume}{orig-entry-16}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{PREFACE}{en-entry-1}
\DepositEntry{0}{CHAPTER I. Curves of Double Curvature}{en-entry-2}
\DepositEntry{0}{CHAPTER II. Quadratic differential forms}{en-entry-3}
\DepositEntry{0}{CHAPTER III. Curvilinear coordinates on surfaces. Conformal representation}{en-entry-4}
\DepositEntry{0}{CHAPTER IV. Fundamental formulae of the theory of surfaces}{en-entry-5}
\DepositEntry{0}{CHAPTER V. Gauss's spherical representation. Tangential coordinates}{en-entry-6}
\DepositEntry{0}{CHAPTER VI. Geodesic curvature. Geodesic lines}{en-entry-7}
\DepositEntry{0}{CHAPTER VII. Applicable surfaces}{en-entry-8}
\DepositEntry{0}{CHAPTER VIII. Deformation of ruled surfaces}{en-entry-9}
\DepositEntry{0}{CHAPTER IX. Evolute surfaces and Weingarten's theorem}{en-entry-10}
\DepositEntry{0}{CHAPTER X. Systems \(\infty^2\) of rays or rectilinear congruences}{en-entry-11}
\DepositEntry{0}{CHAPTER XI. Spaces of \(n\) dimensions. Hypersurfaces and curves of these spaces}{en-entry-12}
\DepositEntry{0}{Chapter XII. Two-dimensional pseudospherical geometry}{en-entry-13}
\DepositEntry{0}{CHAPTER XIII. Geometry of spaces of constant curvature}{en-entry-14}
\DepositEntry{0}{Chapter XIV. Hypersurfaces in spaces of constant curvature}{en-entry-15}
\DepositEntry{0}{Index of the subjects of the first volume}{en-entry-16}
\DepositEntry{-1}{Part III. Simplified Chinese translation (compiled pages)}{part-zh}
\DepositEntry{0}{Title page}{zh-entry-1}
\DepositEntry{0}{About this translation (in Chinese)}{zh-entry-2}
\DepositEntry{0}{Preface}{zh-entry-3}
\DepositEntry{0}{Chapter I}{zh-entry-4}
\DepositEntry{0}{Chapter II}{zh-entry-5}
\DepositEntry{0}{Chapter III}{zh-entry-6}
\DepositEntry{0}{Chapter IV}{zh-entry-7}
\DepositEntry{0}{Chapter V}{zh-entry-8}
\DepositEntry{0}{Chapter VI}{zh-entry-9}
\DepositEntry{0}{Chapter VII}{zh-entry-10}
\DepositEntry{0}{Chapter VIII}{zh-entry-11}
\DepositEntry{0}{Chapter IX}{zh-entry-12}
\DepositEntry{0}{Chapter X}{zh-entry-13}
\DepositEntry{0}{Chapter XI}{zh-entry-14}
\DepositEntry{0}{Chapter XII}{zh-entry-15}
\DepositEntry{0}{Chapter XIII}{zh-entry-16}
\DepositEntry{0}{Chapter XIV}{zh-entry-17}
\DepositEntry{0}{Index of subjects}{zh-entry-18}
\clearpage
\pdfbookmark[0]{About this deposit}{deposit-about-bm}\section*{\hypertarget{deposit-about}{}\zlabel{deposit-about}About this deposit}
\subsection*{This volume}
Volume~I of the second edition, \emph{riveduta e considerevolmente aumentata}, of Luigi Bianchi's \emph{Lezioni di geometria differenziale} (Pisa, Enrico Spoerri, 1902). The deposit holds the whole volume: the title matter, the preface, the fourteen chapters and the index of subjects. The chapters treat curves of double curvature; quadratic differential forms; curvilinear coordinates on surfaces and conformal representation; the fundamental formulae of the theory of surfaces; Gauss's spherical representation and tangential coordinates; geodesic curvature and geodesic lines; applicable surfaces; the deformation of ruled surfaces; evolute surfaces and Weingarten's theorem; rectilinear congruences; spaces of $n$ dimensions; two-dimensional pseudospherical geometry; the geometry of spaces of constant curvature; and hypersurfaces in spaces of constant curvature. Volumes~II (1903) and~III (1909) of the second edition are not transcribed and are not part of this deposit.

The deposit gives the volume three times, as three parts of one document: Part~I, the Italian text; Part~II, an English translation; and Part~III, a Simplified Chinese translation. The contents page links to each chapter in each part, and the PDF's bookmarks lead to the same places.
\begin{itemize}\setlength{\itemsep}{0pt}
\item The Italian keeps Bianchi's text as printed, including his own mistakes in formulas and references.
\item The English and the Chinese correct a mistake of the print only where it is proved, and then with a note at that place which gives the printed reading.
\item Figures 7, 8 and 9 of Chapter~XII are reproduced from the scan; the other figures are redrawn in LaTeX.
\item The page breaks of the print are not marked; page references in the text, and the page numbers of the index of subjects, refer to the 1902 volume.
\end{itemize}

\subsection*{Part III: compiled pages}
Parts~I and~II are compiled by Hexagon from their LaTeX source. Part~III is not: we have not yet found a way to deposit non-Western scripts as LaTeX source on Hexagon, which accepts pdfLaTeX sources and at present has no package or fonts for Chinese in its pdfLaTeX. So the Chinese translation is included here as compiled pages, typeset with LuaLaTeX and the free Fandol fonts, each page as it stands in the edition, with its own page numbers; its text can be selected and searched. Its editable LaTeX source is on GitHub, at \url{https://github.com/KokunoYumeto/bianchi-lezioni} in the folder \texttt{geometria-differenziale/tex/zh-hans}, and the pages will be replaced by the source as soon as Hexagon can compile it. The second page of Part~III says, in Chinese, who made the translation, how it was checked and what the rights are; that page is not part of the edition on GitHub. One stray closing title mark in the Chinese preface was removed for this deposit.

\subsection*{Source}
The text was transcribed from the Internet Archive scan \texttt{lezionidigeomet00unkngoog} (\url{https://archive.org/details/lezionidigeomet00unkngoog}), a Google digitization.

\subsection*{Who made it}
The transcription and the translations are AI-produced. The Italian text was transcribed from the scan and translated into English and Chinese by OpenAI GPT-5.6 Sol in Codex and by OpenAI models in ChatGPT, at reasoning effort ultra, from July to October 2026 (of the edition's 87 Codex sessions, 85 ran GPT-5.6 Sol at reasoning effort ultra); the Chinese was translated from the Italian, with the English as an aid. On 27~October 2026 Claude Opus~5.5 (Anthropic) at effort max compared one section with the scan. The files of the edition were joined into this one document, the Chinese pages were built, and the deposit was checked and posted, by Claude Fable~5.2 (Anthropic) at effort max on 15~December 2026. The words of the edition were not changed; one paragraph break in the Italian and one in the English that fell inside a sentence where two printed pages meet are closed.

\subsection*{How it was checked}
During production the transcription was checked against the scan by AI wherever a reading was in doubt, and every page of the finished Italian and English texts was reviewed visually. This was not a character-by-character comparison of every page.

On 27~October 2026 Claude Opus~5.5 at effort max compared \S\,112 (printed page 247) in Italian, English and Chinese with the scan: text and formulas agree with the print, and the translations are faithful.

The other pages have not had a second check by a different model. Errors may remain in all three. Corrections are welcome through the issues page of the edition, \url{https://github.com/KokunoYumeto/bianchi-lezioni/issues}.

\subsection*{Rights}
Bianchi died in 1928 and the volume appeared in 1902; it is in the public domain. The transcription, the translations, the corrections and the typesetting were produced by AI. They have no human author and, in our understanding, are not protected by copyright; where any right of ours exists nonetheless, it is dedicated to the public domain under CC0~1.0.

\emph{Diritti.} Bianchi mor\`i nel 1928 e il volume apparve nel 1902: l'opera \`e di pubblico dominio. La trascrizione, la traduzione, le correzioni e la composizione tipografica sono state prodotte dall'intelligenza artificiale. Non hanno un autore umano e, a nostro avviso, non sono protette dal diritto d'autore; qualora sussistano comunque nostri diritti, essi sono dedicati al pubblico dominio secondo CC0~1.0.

\clearpage

\DepositPart{Part I. Original text (Italian)}{orig}{bianchi_geometria_1_original}
\DepositPart{Part II. English translation}{en}{bianchi_geometria_1_english}
\includepdf[pages={1},pagecommand={\thispagestyle{empty}\pdfbookmark[0]{Part III. Simplified Chinese translation (compiled pages)}{part-zh-bm}\hypertarget{part-zh}{}\zlabel{part-zh}\pdfbookmark[1]{Title page}{zh-bm-1}\hypertarget{zh-entry-1}{}\zlabel{zh-entry-1}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={2},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{About this translation (in Chinese)}{zh-bm-2}\hypertarget{zh-entry-2}{}\zlabel{zh-entry-2}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={3},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Preface}{zh-bm-3}\hypertarget{zh-entry-3}{}\zlabel{zh-entry-3}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={4},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter I}{zh-bm-4}\hypertarget{zh-entry-4}{}\zlabel{zh-entry-4}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={5-33},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={34},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter II}{zh-bm-5}\hypertarget{zh-entry-5}{}\zlabel{zh-entry-5}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={35-53},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={54},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter III}{zh-bm-6}\hypertarget{zh-entry-6}{}\zlabel{zh-entry-6}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={55-71},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={72},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter IV}{zh-bm-7}\hypertarget{zh-entry-7}{}\zlabel{zh-entry-7}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={73-92},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={93},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter V}{zh-bm-8}\hypertarget{zh-entry-8}{}\zlabel{zh-entry-8}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={94-108},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_01.pdf}
\includepdf[pages={1-3},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={4},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter VI}{zh-bm-9}\hypertarget{zh-entry-9}{}\zlabel{zh-entry-9}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={5-22},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={23},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter VII}{zh-bm-10}\hypertarget{zh-entry-10}{}\zlabel{zh-entry-10}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={24-44},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={45},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter VIII}{zh-bm-11}\hypertarget{zh-entry-11}{}\zlabel{zh-entry-11}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={46-55},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={56},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter IX}{zh-bm-12}\hypertarget{zh-entry-12}{}\zlabel{zh-entry-12}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={57-70},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={71},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter X}{zh-bm-13}\hypertarget{zh-entry-13}{}\zlabel{zh-entry-13}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={72-89},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={90},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter XI}{zh-bm-14}\hypertarget{zh-entry-14}{}\zlabel{zh-entry-14}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={91-108},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_02.pdf}
\includepdf[pages={1-18},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_03.pdf}
\includepdf[pages={19},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter XII}{zh-bm-15}\hypertarget{zh-entry-15}{}\zlabel{zh-entry-15}}]{bianchi_geometria_1_chinese_pages_03.pdf}
\includepdf[pages={20-35},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_03.pdf}
\includepdf[pages={36},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter XIII}{zh-bm-16}\hypertarget{zh-entry-16}{}\zlabel{zh-entry-16}}]{bianchi_geometria_1_chinese_pages_03.pdf}
\includepdf[pages={37-63},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_03.pdf}
\includepdf[pages={64},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Chapter XIV}{zh-bm-17}\hypertarget{zh-entry-17}{}\zlabel{zh-entry-17}}]{bianchi_geometria_1_chinese_pages_03.pdf}
\includepdf[pages={65-99},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_03.pdf}
\includepdf[pages={100},pagecommand={\thispagestyle{empty}\pdfbookmark[1]{Index of subjects}{zh-bm-18}\hypertarget{zh-entry-18}{}\zlabel{zh-entry-18}}]{bianchi_geometria_1_chinese_pages_03.pdf}
\includepdf[pages={101-105},pagecommand={\thispagestyle{empty}}]{bianchi_geometria_1_chinese_pages_03.pdf}
\end{document}